\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext}
\usepackage[nosymbolsc]{newtxmath}
\usepackage{microtype}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\definecolor{ink}{HTML}{192D38}
\definecolor{accent}{HTML}{00685F}
\definecolor{graytext}{HTML}{425B67}
\definecolor{lightline}{HTML}{AEC6C5}
\definecolor{rust}{HTML}{A24627}
\hypersetup{
  pdftitle={Small divisors and unused exits in the walk A399658},
  pdfauthor={Weilin Qi (contributor)},
  pdfsubject={Dyadic return times, modular doubling, and finite walks},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,pdfdisplaydoctitle=true}
\setlist{leftmargin=1.8em,topsep=4pt,itemsep=2pt,parsep=0pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightline}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{firstpage}{
  \fancyhf{}\fancyfoot[C]{\sffamily\small\color{graytext}\thepage}
  \renewcommand{\headrule}{}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.0ex \@plus -.5ex \@minus -.3ex}{1.2ex \@plus .3ex}%
  {\normalfont\large\sffamily\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.3ex \@plus -.5ex \@minus -.3ex}{.7ex \@plus .2ex}%
  {\normalfont\normalsize\sffamily\bfseries\color{accent}}}
\renewcommand\@seccntformat[1]{{\color{accent}\csname the#1\endcsname}\hspace{.72em}}
\makeatother
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}
  {\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\gr}{\mathcal G}
\newcommand{\cs}{\mathcal S}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\head}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{accent}#1.}\enspace}
\newcommand{\ORCID}{0009-0009-6580-5938}

\begin{document}
\renewcommand{\ttdefault}{lmtt}
\thispagestyle{firstpage}
\noindent
{\sffamily\small\bfseries\color{accent}COMBINATORICS \enspace / \enspace NUMBER THEORY}%
\hfill{\sffamily\small\color{graytext}30 December 2026}\par
\vspace{3pt}
\noindent{\color{accent}\rule{\linewidth}{1.1pt}}\par
\vspace{9pt}
{\noindent\fontsize{23}{26}\selectfont\bfseries\color{ink}%
Small divisors and unused exits\\in the walk A399658\par}
\vspace{10pt}
\noindent{\large\bfseries Weilin Qi}\quad
{\sffamily\small\color{graytext}Contributor\quad
\href{https://orcid.org/0009-0009-6580-5938}{ORCID \ORCID}}\par
\vspace{14pt}

\begingroup
\small
\noindent{\sffamily\bfseries\color{accent}Abstract.}\enspace In the integer walk A399658, each departure has length equal to the
visit number at the current site. At the $n$th return to zero the unused
departures form nested layers. For $n=2^k$ we study the third layer, whose
labels are the nonzero residues modulo $M=2n-3$. If $M=qR$ with
$1<q\le R$, all $q-1$ nonzero multiples of $R$ are unused, with the sole
exception $(n,q)=(128,11)$. The proof reduces a possible intersection to
three short product inequalities for the gaps between binary positions.
Counting by reduced denominators gives a totient sum, and a fourth-layer
transition cannot join two of the counted sites. If $P_k$ is the third-layer
count, then $\limsup_{k\to\infty} P_k/k=\infty$. Its mean over any $L$
consecutive exponents is at least a positive constant times $(\log L)^6$
for all sufficiently large $L$, uniformly in the starting exponent. The
finite inequalities and the underlying walk are formalized in Lean~4.
\par\endgroup

\section{A question at a return to zero}\label{sec:intro}

Start at $0$ on the integer line. On the $j$th visit to $x$, jump to
$x-j$ if $x>0$ and to $x+j$ otherwise. A return is a landing at zero.
The first few positions are
\[
  0,\ 1,\ 0,\ 2,\ 1,\ -1,\ 0,\ 3,\ 2,\ 0,\ \ldots
\]
Write $t_n$ for the time of the $n$th return, with $t_0=0$. Ferudun
introduced this sequence as OEIS A399658 and conjectured that
$t_n\ge n^2-5n$~\cite{oeis}. His layer theorem~\cite{ferudun} counts
the difference $n(n+1)-t_n$ by sorting the departures still available
at time $t_n$ into nested sets.

Here is the sorting rule. At site $x$, departure $j$ belongs to layer
$m=d(x)+j$, where $d(x)=x-1$ for $x>0$ and $d(x)=-x$ for $x\le0$.
For $1\le m\le n$, let $U_m$ consist of sites in $V_m=\{1-m,\ldots,m\}$
whose departure in layer $m$ is unused at time $t_n$. Count layers
from the outside, so $U_n$ comes first. Our question is which sites
survive in $U_{n-2}$ when $n$ is a power of two.

Fix $n=2^k$ with $k\ge2$, and put $M=2n-3$. For $x\in V_{n-2}$ write
$y=n-1-x$, so $1\le y<M$. In these labels the third permutation
doubles modulo $M$. We identify a set of sites with its labels when
specifying the coordinate explicitly.
\begin{theorem}[Small divisors]\label{thm:small}
Let $M=qR$ with integers $1<q\le R$. The grid
\[
   \gr_q=\{R,2R,\ldots,(q-1)R\}
\]
lies entirely in the unused third layer if and only if
$(n,q)\ne(128,11)$. In the exceptional case $U_{126}$ is empty.
\end{theorem}

For example, $2\cdot64-3=5\cdot25$. The labels $25,50,75,100$ give
exactly four unused third-layer departures. At $n=128$ the analogous
factorization is $253=11\cdot23$, but the label $23=2^5-2^3-1$ already
comes from a used departure one layer above. This numerical contrast is
explained in Sections~\ref{sec:arith} and~\ref{sec:examples}.

\newpage
\subsection{Consequences for the walk}

Write $P_k=\card{U_{n-2}}$ and $F_k=\card{U_{n-3}}$. We set $P_0=P_1=0$
when averaging over exponents. Define
\begin{equation}\label{eq:def}
  B_k=n^2-3n+k^2+3k+4,\qquad
  E_k=B_k-t_n,\qquad
  W_k=\sum_{\substack{q\mid M,\ 1<q\le\sqrt M\\(n,q)\ne(128,11)}}\varphi(q).
\end{equation}
Here $\varphi$ denotes Euler's totient function. The first two layers
give the upper bound $B_k$. The remainder $E_k$ counts all unused
departures from the third layer inwards.

\begin{theorem}[Counting and descent]\label{thm:count}
For $k\ge2$ one has
\begin{equation}\label{eq:count}
   W_k\le P_k\le E_k,\qquad F_k+2W_k\le 2P_k.
\end{equation}
If $P_k=W_k$, then $t_n=B_k-W_k$. In particular, if $M$ is composite
and $n\ne128$, then $t_n\le B_k-(p-1)$, where $p$ is the least prime
factor of $M$.
\end{theorem}

Distinct grids can overlap. The sum defining $W_k$ counts a label $y$
just once, by the denominator of $y/M$ in lowest terms. The second
inequality in~\eqref{eq:count} constrains how many of these labels can
survive a further descent. We prove both assertions in
Section~\ref{sec:count}.

\begin{theorem}[Growth in the exponent]\label{thm:growth}
For all integers $C,K\ge0$ there is $k>K$ with $P_k>Ck$.
Moreover, let $D=788\,785\,321\,195$. For all integers $s\ge0$, $m\ge1$
and $L\ge10D^m$,
\begin{equation}\label{eq:mean}
    \frac1L\sum_{i=0}^{L-1} P_{s+i}\ \ge\ \frac{(m+1)^6-1}{2}.
\end{equation}
Thus the mean is $\gg(\log L)^6$ as $L\to\infty$, uniformly in $s$.
\end{theorem}

The first assertion uses one large divisor at a carefully chosen
exponent. The second uses many recurring divisors in every long interval.
A single large value need not increase the mean on every interval,
and a growing mean alone would not imply that $P_k/k$ is unbounded.
The threshold in~\eqref{eq:mean} already exceeds $7\cdot10^{12}$
for $m=1$.

\subsection{Prior work and scope}

Ferudun's layer theorem~\cite{ferudun} and Archuleta's formalization
\cite{archuleta} give a doubling-cycle description of the walk.
Archuleta's \code{return\_time\_pow\_two} gives
$t_n\le n^2-3n+2k^2+6k+6$. In a public discussion~\cite{discussion}, wzharies gave a nested-set
formulation and computed the two outer counts at $k=66$. RTChou67
described the second layer by one cyclic block of ones and recorded
the signed third-layer seeds in the comment of 22 December. We give proofs of those ingredients to fix the indexing.
The arithmetic step in Section~\ref{sec:arith} characterizes intersections of these seeds
with the grids in Theorem~\ref{thm:small}.

The conjectured lower bound for $t_n$ would require an upper bound
of $6n$ on the \emph{total} number of unused exits.
A note by cyanseek~\cite{cyan} gives an upper estimate of order
$n\log n/\log\log n$ for that total. Our lower bounds on $P_k$ improve
upper bounds for $t_n$ along the dyadic indices. They leave the
conjectured lower bound open.

\newpage
\section{How the first two layers determine the seeds}\label{sec:layers}

\subsection{A finite model}

For the moment $n$ is any positive integer. At each site use the
departures of levels at most $n$ in increasing order. At level $m$ the
map on $V_m$ is
\[
  T_m(x)=
  \begin{cases}
     2x-m-1 &\text{if }x>0,\\
     2x+m   &\text{if }x\le0 .
  \end{cases}
\]
Indeed, the jump length is $m-d(x)$. In coordinates $y_m=m+1-x$,
the new label is the representative of $2y_m\bmod(2m+1)$ in
$\{1,\ldots,2m\}$. Thus $T_m$ is a permutation. Call a layer set
invariant if it is a union of cycles of its permutation.

\begin{lemma}[Layer theorem {\cite{ferudun,discussion}}]\label{lem:layers}
The walk reaches its $n$th return within $n(n+1)$ steps. The sets $U_m$
are the componentwise largest nested sets $U_1\subseteq\cdots\subseteq U_n$
with $U_m\subseteq V_m\setminus\{0\}$ and $T_m(U_m)=U_m$. In particular,
\begin{equation}\label{eq:layer}
      t_n+\sum_{m=1}^n\card{U_m}=n(n+1).
\end{equation}
\end{lemma}

\begin{proof}
The directed graph of available departures is balanced at each site
because each layer is a permutation. Following the prescribed lists
until stuck must end at zero. At any other endpoint the number of
arrivals would exceed the available indegree. The root has then used
all $n$ of its departures, so the stopping time is exactly $t_n$.
There are $\sum_{m=1}^n 2m=n(n+1)$ arcs, giving~\eqref{eq:layer}.

The unused arcs form a balanced graph too. They occur at the ends of
the lists, so their source sets are nested and avoid zero. The target
of an unused arc at the top has an unused departure and therefore
belongs to $U_n$. This proves $T_n(U_n)\subseteq U_n$, hence equality.
Remove these cycles and repeat downwards.

Conversely, delete the arcs of any family satisfying the stated
conditions. Balance is preserved, each remaining list is an initial
segment, and zero still has $n$ departures. The same stopping argument
recovers the original walk through $t_n$. Thus every deleted arc was
unused.
\end{proof}

It follows that the top used set $V_n\setminus U_n$ is the cycle of
zero. At level $m<n$ take the used sites from level $m+1$ that are still
in $V_m$ and close them under $T_m$. This gives the used set at $m$.
Indeed, its complement is the largest invariant subset of $U_{m+1}$
inside $V_m$. It extends to an admissible family by keeping the upper
sets and taking all lower ones empty. In labels, restriction drops the
two endpoints and subtracts one from each remaining label.

\subsection{Two binary positions}

Return to $n=2^k$ and put $\ell=k+1$, so $2n=2^\ell$. The top root label
$n+1$ doubles to $1$. Since $2^\ell\equiv-1\pmod{2n+1}$, the entire
top used set in labels is $\{\pm2^i:0\le i<\ell\}$ modulo $2n+1$.
These $2\ell$ labels are distinct, since the positive representatives
$2^i$ are at most $n$ and the reflected ones exceed $n$.

In the second layer the inherited labels are $\pm(2^i-1)$ for
$1\le i<\ell$ modulo $2n-1$. Doubling rotates the exponents because
$2^\ell\equiv1\pmod{2n-1}$. The used labels are therefore exactly
\begin{equation}\label{eq:pairs}
    2^j-2^i\pmod{2n-1},\qquad 0\le i,j<\ell,\quad i\ne j.
\end{equation}

\newpage
Every ordered pair occurs by rotating a pair with one exponent zero.
For $i<j$ the positive difference lies in $[2^{j-1},2^j)$, so it
determines $j$ and then $i$. These positive differences are at most
$n-1$, and their negatives have representatives at least $n$.
The second used set thus has size $\ell(\ell-1)$.

The unused counts in the first two layers are $2n-2\ell$ and
$2(n-1)-\ell(\ell-1)$. Substituting into~\eqref{eq:layer} gives
\begin{equation}\label{eq:tail}
     t_n=B_k-E_k,\qquad E_k=\sum_{m=1}^{n-2}\card{U_m}.
\end{equation}
Passing down one more level sends the two orientations of a difference
to opposite labels modulo $M$. The inherited labels, which we call
\emph{seeds}, are
\begin{equation}\label{eq:seed}
   \pm A_{ij}\pmod M,\qquad
   A_{ij}=2^j-2^i-1,\qquad 0\le i<j\le k,\quad (i,j)\ne(0,1).
\end{equation}
The omitted difference $1$ accounts for the two dropped endpoints.
All $A_{ij}$ displayed in~\eqref{eq:seed} are positive.

\section{The small-divisor obstruction}\label{sec:arith}

Fix $M=qR$ with $1<q\le R$. The grid $\gr_q$ is invariant under
doubling modulo $M$. Hence it is unused exactly when it contains no
seed. Since $R\mid M$, it suffices to decide whether $R\mid A_{ij}$.
We will show that this divisibility forces the exceptional pair.

\subsection{Three gaps}

Suppose $R\mid A_{ij}$. Encode the exponents by
\[
    u=2^i,\qquad v=2^{j-i},\qquad w=2^{\ell-j}.
\]
Then $v,w\ge2$, $uvw=2n$ and $M=uvw-3$. Set
\[
    A=uv-u-1,\qquad B=(u+1)w-3,\qquad C=v(w-3)+3 .
\]
The identities $wA+B=M$, $vB-C=M$ and $uC+3A=M$ imply $R\mid B,C$.
Write $A=aR$, $B=bR$, $C=cR$. We obtain
\begin{equation}\label{eq:triangle}
       wa+b=q,\qquad vb-c=q,\qquad uc+3a=q .
\end{equation}
Here $a,b>0$, and $b,c$ are odd since $R,B,C$ are odd.

From $wa<q\le R$ and $Rb<(u+1)w$ it follows that $ab<u+1$, so
$ab\le u$. If $u=1$, then $a=1$ and $A=v-2$ would be even and equal
to the odd integer $R$. Thus $u\ge2$, and $a$ is odd as well.

If $w=2$, then $cR=3-v$. A positive $c$ is impossible since $R\ge2$.
A negative $c$ gives $v<q\le R$ by~\eqref{eq:triangle}, contradicting
$|c|R=v-3$. Hence $w\ge4$ and $c>0$.

The inequality $wa<R$ now combines with $Rc<vw$ to give $ac<v$.
Likewise $uc<R$ and $Rb<(u+1)w$ give $ubc<(u+1)w$. Since $u\ge2$,
our three bounds are
\begin{equation}\label{eq:short}
       ab\le u,\qquad ac<v,\qquad 2bc<3w .
\end{equation}
We use repeatedly that two powers of two $x<y$ satisfy $x\mid y$
and $2x\le y$.

\newpage
\subsection{When \texorpdfstring{$v\le u$}{v is at most u}}

Write $u=dv$, where $d$ is a power of two. By~\eqref{eq:triangle},
\begin{equation}\label{eq:h}
        3a+c=hv,\qquad h=b-dc\ge1 .
\end{equation}
Suppose first that $c>1$. Then $c\ge3$ and $3a+c\le2ac<2v$,
so $h=1$. The case $c=3$ would give $3\mid v$, hence $c\ge5$.
If $a\ge3$, then $(a-1)(c-3)\ge4$, giving $ac>3a+c=v$.
This contradicts $ac<v$. Thus $a=1$,
$c=v-3$ and $v\ge8$. Substituting $b=d c+1$ in~\eqref{eq:triangle}
gives
\[
       w=d(v-3)(v-1)+2 .
\]
Since $v\ge8$, we have
\[
    v^2/2 < v^2-4v+3=(v-3)(v-1)\le v^2-29 .
\]
Hence $w$ would lie strictly between the consecutive powers of two
$dv^2/2$ and $dv^2$. This rules out $c>1$.

Now $c=1$, so $a<v$ and $3a+1=hv$ force $h=1$ or $2$.
For $h=1$, use $v=3a+1$ and $b=d+1$ in~\eqref{eq:triangle} to obtain
\[
           (3d+3-w)a=1 .
\]
Consequently $a=1$, $v=4$ and $w=3d+2$. Since $w>2d$ we have
$w\ge4d$, whence $d\le2$. The value $d=1$ gives $w=5$, leaving only
\begin{equation}\label{eq:exception}
       (u,v,w)=(8,4,8),\qquad (a,b,c)=(1,3,1),\qquad q=11 .
\end{equation}

For $h=2$ we have $2v=3a+1$ and $b=d+2$. In this case
$wa+d+2=dv+3a$ and $a(d+2)\le dv$ by~\eqref{eq:triangle}
and~\eqref{eq:short}. Eliminating $v$ gives
\[
        (3d+6-2w)a=d+4,\qquad 4a\le d(a+1).
\]
The equation implies $w>d$, since $w\le d$ would give a left side
of at least $d+6$. Thus $w\ge2d$, and $0<3d+6-2w\le6-d$ implies
$d<6$. If $a=1$, then $w=d+1$
and $d\ge2$, which is impossible. Otherwise $a\ge3$ is odd, so the
inequality gives $d\ge3$. The only possibility is $d=4$. Now
$8\le w<9$ forces $w=8$ and $a=4$, again impossible.

\subsection{When \texorpdfstring{$u<v$}{u is less than v}}

We have $2u\le v$ and $b+c=vb-wa$. The smaller of $v$ and $w$
therefore divides $b+c$.

\head{Case $v\le w$}
Write $w=dv$. Then $b+c\ge v$. By~\eqref{eq:short},
$a(b+c)<u+v\le3v/2$. Thus $a=1$ and $b+c=v$, which gives $b=d+1$.
Since $b\le u$, we have $d<u$ and hence $2d\le u$.
Using $c=v-d-1$ in~\eqref{eq:triangle} now yields
\[
       (u-d)v=ud+u+d-2 .
\]
The left side is at least $u^2$. The right side is at most
$(u^2+3u-4)/2<u^2$, a contradiction.

\newpage
\head{Case $w<v$}
Write $v=dw$. Then $w\mid b+c$, and
$b+c\le bc+1<3w/2+1<2w$, so $b+c=w$ and $db-a=1$.
If $b,c\ge3$, then $2bc\ge3(b+c)=3w$, contrary to~\eqref{eq:short}.
As both are odd, one equals $1$.

If $b=1$, then $c=w-1$ and $a=d-1$. Equation~\eqref{eq:triangle}
becomes
\[
         (w-3)(d-u)=w+2u-4 .
\]
Thus $d>u$ and $d\ge2u$. When $w=4$, the equation gives $d=3u$,
impossible for powers of two. When $w\ge8$, it implies
$(w-5)u\le w-4$, impossible for $u\ge2$.

If $c=1$, then $b=w-1$ and $a=d(w-1)-1$. Now
$u=d(w-3)(w-1)+2>dw/2=v/2$ since $w\ge4$, again impossible.

This exhausts the cases. In~\eqref{eq:exception}, $uvw=256$ gives
$n=128$ and $R=23$. Conversely $A_{3,5}=23$, so the grid is hit.
The calculation in Section~\ref{sec:examples} proves the remaining
assertion of Theorem~\ref{thm:small} about the entire layer.

\section{Counting the union and descending once more}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Let $G$ be the union of the grids in Theorem~\ref{thm:small} with the
exception omitted. In site coordinates $G\subseteq U_{n-2}$.
In label coordinates, membership in $\gr_q$ means that the reduced
denominator of $y/M$ divides $q$. The denominators included in
$W_k$ are closed under taking divisors larger than one. For each
such denominator $q$, precisely $\varphi(q)$ labels have that reduced
denominator. Therefore $\card G=W_k\le P_k\le E_k$. If $M$ is composite
and $n\ne128$, its least prime factor $p$ qualifies and contributes $p-1$.

Set $F=U_{n-3}$. For $x\in F$, let $y$ and $y'$ be the third-layer
labels of $x$ and $T_{n-3}(x)$. In fourth-layer labels doubling sends
$y-1$ to $y'-1$ modulo $M-2$, so $y'=2y-1$ or $2y+1-M$.
Suppose that both sites belong to $G$. Put $g=\gcd(y,M)$ and
$g'=\gcd(y',M)$. Then both $g$ and $g'$ exceed $\sqrt M$. Indeed, $M\equiv5\pmod8$ is not a square,
and the reduced denominators are at most $\sqrt M$. Yet $y'\equiv
2y\pm1\pmod M$ implies $\gcd(g,g')=1$. This would give $gg'\mid M$
and $gg'>M$.

The permutation $T_{n-3}$ thus injects $F\cap G$ into $F\setminus G$.
Since $F\subseteq U_{n-2}$, we get
\[
  F_k\le 2\card{F\setminus G}\le 2(P_k-W_k).
\]
If $P_k=W_k$, then $F$ and all layers below it are empty by nesting.
Now~\eqref{eq:tail} gives $t_n=B_k-W_k$.
\end{proof}

\head{An equality test}
The formula~\eqref{eq:tail} and nesting give $t_n=B_k$ exactly when
$P_k=0$, or equivalently when the seeds meet every doubling cycle
modulo $M$. Apart from $n=128$ this requires $M$ to be prime.
One sufficient condition is that $M$ be prime and every nonzero
residue be of the form $\pm2^j\bmod M$, since $1$ and $-1$ are
seeds for $k\ge2$. The criterion involves only the third permutation,
even though equality concerns the whole walk.

\head{An overlap example}
For $k=18$ one has $M=524285=5\cdot23\cdot47\cdot97$.
The eligible denominators are $5,23,47,97,115,235,485$.
The grid for $115$, for instance, contains both the grid for $5$
and the grid for $23$. Here the sum of the seven grid sizes is
$1000$, whereas their union has size
\[
       W_{18}=4+22+46+96+88+184+384=824 .
\]

\newpage
\section{Two exact returns}\label{sec:examples}

The following examples illustrate the test before any long walk is
simulated. Write $\langle y\rangle_M$ for the orbit of $y$ under
doubling modulo $M$.

\begin{center}
\vspace{4pt}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  txt/.style={font=\small\sffamily,text=graytext},
  lab/.style={font=\small,text=ink},
  cycle/.style={->,draw=accent,line width=.72pt,shorten <=3.1pt,shorten >=3.2pt}]
  \node[anchor=west,txt] at (0,0.1) {$n=64$};
  \node[anchor=west,txt] at (0,-.34) {$M=125$};
  \node[anchor=west,txt] at (0,-1.53) {$n=128$};
  \node[anchor=west,txt] at (0,-1.97) {$M=253$};
  \foreach \j/\lab in {1/25,2/50,3/75,4/100}{
    \coordinate (a\j) at ({1.75+2.45*\j},0);
    \fill[accent] (a\j) circle[radius=2.7pt];
    \node[lab,above=16pt] at (a\j) {$\lab$};
  }
  \draw[cycle] (a1) -- (a2);
  \draw[cycle] (a2) to[bend left=19] (a4);
  \draw[cycle] (a4) -- (a3);
  \draw[cycle] (a3) .. controls +(0,-1.16) and +(0,-1.16) .. (a1);
  \draw[lightline,line width=.55pt] (3.22,-1.66)--(12.84,-1.66);
  \foreach \j/\lab in {1/23,2/46,3/69,4/92,5/115,6/138,7/161,8/184,9/207,10/230}{
    \coordinate (b\j) at ({2.68+.974*\j},-1.66);
    \draw[graytext,line width=.85pt,fill=white] (b\j) circle[radius=2.6pt];
    \node[lab,below=4pt] at (b\j) {$\lab$};
  }
  \foreach \j in {1,10} {
    \fill[rust] (b\j) circle[radius=3pt];
    \node[font=\footnotesize\sffamily,text=rust,above=4pt] at (b\j) {seed};
  }
\end{tikzpicture}\par\vspace{6pt}
\parbox{.96\linewidth}{\small\color{graytext}\textbf{Figure 1.}
The four labels of $\gr_5$ form one unused cycle at $n=64$.
At $n=128$ the two marked seeds in $\gr_{11}$ lie on a cycle
containing all ten labels.}
\end{center}

\head{The four survivors at $n=64$}
Here $M=125$. The seeds $1$ and $5$ come from $(i,j)=(1,2)$
and $(1,3)$. Their orbits have lengths $100$ and $20$ respectively.
Indeed, $2^{10}\equiv-1\pmod{25}$,
$2^{50}\equiv-1\pmod{125}$ and $2^{20}\not\equiv1\pmod{125}$.
Together with $2^4\not\equiv1\pmod{25}$ these determine the orders.
The orbits cover the units and the multiples of $5$ that are not
multiples of $25$. Thus $P_6=W_6=4$ and $t_{64}=3958$.

\head{The exception at $n=128$}
Here $M=11\cdot23$. The seeds include $\pm1,\pm11,23$, obtained from
$(1,2),(2,4),(3,5)$ and reflection. The orders of $2$ modulo $11$
and $23$ are $10$ and $11$, since $2^5\equiv-1\pmod{11}$,
$2^2\not\equiv1\pmod{11}$ and $2^{11}\equiv1\pmod{23}$.
Thus $\langle1\rangle_M$ and $\langle-1\rangle_M$ are distinct orbits
of length $110$ and cover the units. The orbits of $\pm11$ have length
$11$ each and are distinct, and the orbit of $23$ has length $10$.
This accounts for all $252$ labels. Hence $P_7=W_7=0$ and
$t_{128}=16074$.

\subsection{What the bound misses}

\begin{center}
\small
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rrrcrrrr@{}}
\toprule
$k$ & $n$ & $t_n$ & $M$ & $W_k$ & $P_k$ & $F_k$ & $E_k$\\
\midrule
 6 & 64 & 3\,958 & $5^3$ & 4 & 4 & 0 & 4\\
 7 & 128 & 16\,074 & $11\cdot23$ & 0 & 0 & 0 & 0\\
10 & 1\,024 & 1\,045\,634 & $5\cdot409$ & 4 & 4 & 0 & 4\\
12 & 4\,096 & 16\,764\,922 & $19\cdot431$ & 18 & 190 & 0 & 190\\
14 & 16\,384 & 268\,379\,990 & $5\cdot6553$ & 4 & 6\,556 & 0 & 6\,556\\
15 & 32\,768 & 1\,073\,642\,872 & $13\cdot71^2$ & 82 & 922 & 0 & 922\\
\bottomrule
\end{tabular}
\end{center}
\noindent
At $k=12$, for instance, the $18$ labels of reduced denominator $19$
are joined by $172$ unused labels of denominator $431$. Only some of
the labels with this larger denominator survive. The small-divisor
test makes no prediction for a denominator this large. In the next
section we derive the count $190$ directly.

\newpage
\section{Spacing between multiples}\label{sec:spacing}

The fourth-layer argument has a variant for any two consecutive
layers. Instead of restricting the size of a divisor, one can bound
how often its multiples occur along a cycle.

\begin{proposition}[Spacing]\label{prop:spacing}
Let $F\subseteq V_m$ be invariant under $T_m$ and let $d>1$ divide
$2m+3$. In the labels of the next outer layer put $y(x)=m+2-x$. Then
\begin{equation}\label{eq:spacing}
  \big(1+\lfloor\log_2 d\rfloor\big)
  \card{\{x\in F:d\mid y(x)\}}\le \card F.
\end{equation}
If $F\subseteq T\subseteq V_{m+1}$ and $p,r$ are divisors of $2m+3$
with $p,r\ge4$, then
\[
  \card F\le 3\card{\{x\in T:p\nmid y(x),\ r\nmid y(x)\}}.
\]
\end{proposition}
\begin{proof}
At each step $y(T_m x)\equiv2y(x)\pm1\pmod d$. Starting at a
multiple of $d$, after $i\ge1$ steps the label is congruent to an
odd integer $e$ with $|e|\le2^i-1$. Indeed, each step replaces the
error by twice the error plus or minus one. For $2^i\le d$ this
precludes another multiple of $d$. Thus the images of the set of
multiples under the first $1+\lfloor\log_2 d\rfloor$ iterates,
starting with the identity, are disjoint subsets of $F$ of equal
size. This proves~\eqref{eq:spacing}. Each of $p$ and $r$ can account
for at most one third of $F$. The sites divisible by neither belong
to $T$, giving the second assertion.
\end{proof}

\subsection{Recovering the return at \texorpdfstring{$n=4096$}{n = 4096}}

Take $M=8189=19\cdot431$. We can explain every one of the $190$
unused labels in Section~\ref{sec:examples} without following the walk
for more than sixteen million steps. Call the union of the doubling
orbits of $a$ and $-a$ a signed orbit. Modulo the prime $431$ the
order of $2$ is $43$, since $2^{43}\equiv1$ and $43$ is prime.
The nonzero residues split into five signed orbits of size $86$.
The value $a^{86}\bmod431$ distinguishes them, since it is constant
on each and a polynomial of degree $86$ has at most $86$ roots in a
given fiber.

Modulo $19$ the order is $18$ ($2^9\equiv-1$, $2^6\equiv7$ and
$2^2\equiv4$). A unit modulo $M$ therefore has a signed orbit of
size $2\cdot18\cdot43=1548$, as $-1$ is not a power of $2$ modulo
$431$. There are $\varphi(M)=18\cdot430=7740$ units and hence five
such orbits. The seeds $1,5,7,11,62$ have
distinct $86$th powers modulo $431$, respectively
$1,405,95,116,245$. They meet all five.

For the multiples of $19$, divide the label by $19$ and work modulo
$431$. To find every positive seed divisible by $19$, solve
$2^j\equiv 2^i+1\pmod{19}$ in the range of~\eqref{eq:seed}. Comparing
the list of powers $1,2,4,8,16,13,7,14,9,18,17,15,11$ with its
translate by one gives the following table.
\begin{center}
\small
\setlength{\tabcolsep}{10pt}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$(i,j)$ & $(5,7)$ & $(3,8)$ & $(4,10)$ & $(7,11)$\\
\midrule
$z=A_{ij}/19$ & $5$ & $13$ & $53$ & $101$\\
$z^{86}\bmod431$ & $405$ & $405$ & $95$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Thus three signed orbits are used. Two remain, with
$2\cdot86=172$ labels. The $18$ nonzero multiples of $431$ are unused
by Theorem~\ref{thm:small}. Hence $P_{12}=190$.

All these sites have labels divisible by $19$ or $431$. Apply
Proposition~\ref{prop:spacing} with $m=n-3$, $F=U_{n-3}$ and
$T=U_{n-2}$. It gives $F_{12}=0$, so
$t_{4096}=B_{12}-190=16\,764\,922$.

\newpage
\section{Large values and long intervals}\label{sec:growth}

Theorem~\ref{thm:small} turns a divisor of $2^{k+1}-3$ into a
population of unused sites. To make a single value of $P_k/k$ large,
we arrange for the divisor to be much larger than a period of doubling.
To bound a mean, it is enough to find many different divisors that
recur.

\subsection{A large divisor at one exponent}

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm:growth}]
Consider triples $(a,Q,H)$ satisfying
\[
     a\ge3,\qquad Q=2^a-3,\qquad H>0\text{ even},\qquad
     2^H\equiv1\pmod Q .
\]
Start with $(3,5,4)$. We construct a new triple with more than twice
the ratio $Q/H$. Put $J=\varphi(Q^2)$ and $a'=a+J$. Euler's theorem
gives $2^J=1+Q^2z$ for a positive integer $z$. Therefore
\[
       Q'=2^{a'}-3=QC,\qquad C=1+Q\,2^a z .
\]
Here $C$ is odd, $C>2$, and $\gcd(Q,C)=1$. Set $H'=H\varphi(C)/2$.
Both $H$ and $\varphi(C)$ are even, so $H'$ is an even common
multiple. Euler's theorem modulo $C$ and the original congruence
modulo $Q$ give $2^{H'}\equiv1\pmod{Q'}$. Since $2H'<HC$,
we have $Q'/H'>2Q/H$.

For any triple in this sequence, $2^H-1\ge Q=2^a-3$ gives $H\ge a$.
Take $k=a+2H-1$. Then $k\ge8$, $k<3H$ and
\[
       Q\mid 2^{k+1}-3,\qquad Q^2+3\le (Q+3)^2=2^{2a}\le2^{k+1}.
\]
Theorem~\ref{thm:small} gives $P_k\ge Q-1$. The integers $a$ tend to
infinity and $Q/H$ is unbounded, proving the assertion.
\end{proof}

The initial triple yields $k=10$ and the four labels with reduced
denominator $5$ in Section~\ref{sec:examples}. Already the next step
uses $a'=23$. The construction proves unboundedness without giving
a practical scale for finding large ratios.

\subsection{Counting periodic contributions}

Call $q>1$ recurring if it is odd and $2^a\equiv3\pmod q$ for some
nonnegative integer $a$. The following finite estimate uses no
hypothesis about the distribution of primes.

\begin{lemma}\label{lem:block}
Let $\cs$ be any finite set of recurring integers at most $L/10$.
For every $s\ge0$ and $L\ge1$,
\[
        2\sum_{i=0}^{L-1}P_{s+i}\ \ge\ L\card{\cs}.
\]
\end{lemma}

\begin{proof}
Fix $q\in\cs$. Every interval of $\varphi(q)$ consecutive exponents $k$
contains one with $k+1\equiv a\bmod\varphi(q)$, hence $q\mid2^{k+1}-3$.
Discard the first $2q+4$ places of the block. On the rest, $k\ge8$
and $q^2<2^k$ since $q<2^q$. Thus each hit contributes $\varphi(q)$
to $W_k$. Splitting into complete intervals of length $\varphi(q)$
gives at least $L-(2q+4)-\varphi(q)\ge L/2$ in total.
Theorem~\ref{thm:count} allows these contributions to be added.
\end{proof}

\newpage
\subsection{A family with six independent prime exponents}

Here is a useful way to supply the set $\cs$ in Lemma~\ref{lem:block}.
It suffices to verify two congruences at a single fixed modulus.

\begin{lemma}\label{lem:lifting}
Suppose $D>3$ is odd, $H\ge1$, $A\ge0$ and
\begin{equation}\label{eq:lifting}
  2^A\equiv3\pmod D,\qquad 2^H=1+Db,\qquad \gcd(b,D)=1.
\end{equation}
For every $m\ge1$ all divisors $q>1$ of $D^m$ are recurring.
\end{lemma}

\begin{proof}
For $p\mid D$ prime write $\nu_p$ for the $p$-adic valuation. The
odd-prime lifting-the-exponent identity gives, for $r\ge1$,
\begin{equation}\label{eq:lte}
  \nu_p\big((2^H)^r-1\big)=\nu_p(D)+\nu_p(r).
\end{equation}
For completeness, if $X=1+p^t u$ with $t\ge1$ and $p\nmid u$, the
binomial expansion shows $\nu_p(X^j-1)=t$ for $p\nmid j$.
For $j=p$ the first term after $1$ has valuation $t+1$ and all later
terms have valuation at least $t+2$ because $p$ is odd. Iterating
this observation gives~\eqref{eq:lte} with $X=2^H$.

Consider the $D^{m-1}$ residues
\[
     2^{A+Hi}\pmod{D^m},\qquad 0\le i<D^{m-1}.
\]
All reduce to $3$ modulo $D$. If two were equal, cancellation of a
power of $2$ would give $D^m\mid (2^H)^r-1$ for a positive difference
$r<D^{m-1}$. By~\eqref{eq:lte}, $D^{m-1}\mid r$, a contradiction.
Thus the residues exhaust the entire class of $3$ modulo $D$ inside
$\Z/D^m\Z$. One of them equals $3$ modulo $D^m$, which proves the
claim on reducing modulo any $q\mid D^m$ with $q>1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
Take
\begin{align*}
   D &= 5\cdot19\cdot23\cdot97\cdot1873\cdot1987
      =788\,785\,321\,195,\\
   A &= 1075,\qquad H=6\,815\,952,\qquad c=752\,742\,134\,991.
\end{align*}
The six factors displayed are distinct primes. The checks for
\eqref{eq:lifting} reduce to the small residue computations
\[
     2^A\equiv3\pmod D,\qquad
     2^H\equiv1+Dc\pmod{D^2},\qquad \gcd(c,D)=1 .
\]
In particular $b=(2^H-1)/D$ is congruent to $c$ modulo $D$.
One may verify the second congruence by successively raising $2$ to
the powers $1584$, $13$ and $331$, reducing modulo $D^2$ each time.
The supplementary code checks all three assertions.

There are $(m+1)^6-1$ divisors of $D^m$ other than $1$.
Lemma~\ref{lem:lifting} makes them all recurring, and $10D^m\le L$
puts all of them within the range of Lemma~\ref{lem:block}.
This proves~\eqref{eq:mean}. Taking
$m=\lfloor\log_D(L/10)\rfloor$ for $L\ge10D$ gives the uniform
asymptotic lower bound.
\end{proof}

The choice of six primes is a concrete certificate. More generally,
a fixed $D$ satisfying~\eqref{eq:lifting} with $r$ distinct prime
factors gives the same conclusion with exponent $r$, since
$D^m$ has at least $(m+1)^r$ divisors.

\newpage
\section{Verification and provenance}\label{sec:check}

\subsection{Formal statements}

The file \code{anc/DyadicWalk.lean} uses Lean 4.36.0 and Mathlib
revision \code{fc4f59e577fe}. It starts with the list of earlier
positions and the bounded return query adapted from
Formal Conjectures~\cite{formal}. The proof establishes that this
query succeeds and derives the layer theorem from the walk. The main declarations lie in
\code{ReverseRotor.Dyadic}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declarations\\
\midrule
Two outer layers and~\eqref{eq:tail} &
\code{exact\_pair}\\
Theorem~\ref{thm:small} &
\code{seed\_obstruction}, \code{grid\_iff}, \code{example128}\\
Theorem~\ref{thm:count} &
\code{totient\_bound}, \code{fourth\_bound}, \code{exact\_when\_full}\\
Proposition~\ref{prop:spacing} &
\code{spacing\_bound}, \code{two\_divisors}\\
Individual growth &
\code{unbounded\_third}\\
Lemma~\ref{lem:block} and~\eqref{eq:mean} &
\code{block\_bound}, \code{block\_powers}, \code{sixth\_power\_mean}\\
Two exact returns &
\code{example64}, \code{example128}\\
\bottomrule
\end{tabular}
\end{center}

The asymptotic mean statement follows on paper from the formalized
finite inequality. The residue calculation for $k=12$ and the additional rows
in Section~\ref{sec:examples} are checked separately in Python. The axiom audit for the principal declarations
reports only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The module also passed kernel replay with \code{leanchecker}.

\subsection{Numerical checks}

The standard-library Python program \code{anc/check\_examples.py}
compares a direct walk against the descending cycle calculation.
The run through $n=32\,768$ matched all $10\,000$ terms in the
OEIS reference table~\cite{oeis}. For each $2\le k\le15$, the two
calculations agreed on the return time and used sets. A separate check
of~\eqref{eq:seed} for $2\le k\le256$ examined $2\,828\,800$ positive
seeds. The only one with $\gcd(A_{ij},M)^2\ge M$ was
$(k,i,j)=(7,3,5)$. These computations are independent of the Lean proof.

\subsection{Use of AI}

The manuscript is primarily AI-generated. OpenAI Codex (GPT-6)
developed the arguments, formalized them in Lean, implemented the
checks, searched the literature and drafted the text. Gemini Neon Xhigh
via agy suggested the binary-position description, independently
obtained the exceptional pair and suggested the fourth-layer
separation argument. Weilin Qi is the submitting contributor.

\end{document}